\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage[hmargin=29mm,vmargin=26mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Grothendieck property of Lipschitz spaces over normed spaces},
  pdfauthor={Samir Hamad}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\U}{\mathcal U}
\newcommand{\mean}{\mathfrak m}
\DeclareMathOperator{\Lip}{Lip}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\dist}{dist}

\title[The Grothendieck property of Lipschitz spaces]
{The Grothendieck property of Lipschitz spaces\\ over normed spaces}
\author{Samir Hamad}
\date{December 15, 2026}
\email{hamad@math.uni-kiel.de}

\begin{document}
\pagestyle{plain}

\begin{abstract}
For a real normed space $X$, we prove that $\Lip_0(X)$ is
Grothendieck if and only if $\dim X\le 1$. For every $X$ of
dimension at least two we construct a linear operator from
$\Lip_0(X)$ onto $c_0$ that maps the closed unit ball onto the
closed unit ball. The construction uses a two-dimensional lattice
and applies also to $\Lip_0(\Z^n)$ for every $n\ge2$.
\end{abstract}

\maketitle

\section{Introduction}

All spaces are real. For a pointed metric space $(M,d,0)$, let
$\Lip_0(M)$ be the Banach space of functions $f\colon M\to\R$
vanishing at $0$ with finite norm
\[
  \|f\|_{\Lip}=\sup_{x\ne y}\frac{|f(x)-f(y)|}{d(x,y)}.
\]
We write $B_E$ for the closed unit ball of a Banach space $E$.
Recall that $E$ is \emph{Grothendieck} if every weak$^*$ null
sequence in $E^*$ is weakly null.

Bargetz, K\k{a}kol and Sobota \cite[Problem~6.4]{BKS} asked
whether there is an infinite-dimensional Banach space $X$ for
which $\Lip_0(X)$ is Grothendieck. They also asked this question
for the Euclidean plane \cite[p.~33, variant~(3)]{BKS}.
Their Corollary~5.7 gives an $\ell_1$ quotient of $\Lip_0(M)$
whenever $M$ contains a bi-Lipschitz copy of the unit sphere of $c_0$.

The answer in the infinite-dimensional case is negative
\cite[Corollary~6.1]{H}. We settle the finite-dimensional case
by constructing a quotient onto $c_0$.

\begin{theorem}\label{main}
Let $X$ be a real normed space with $\dim X\ge2$. There is a
bounded linear operator $Q\colon\Lip_0(X)\to c_0$ such that
\[
                    Q(B_{\Lip_0(X)})=B_{c_0}.
\]
In particular, $\Lip_0(X)/\ker Q$ is isometric to $c_0$ and
$\Lip_0(X)$ is not Grothendieck. The same assertions hold with
$X$ replaced by the Euclidean lattice $\Z^n$ for every $n\ge2$.
\end{theorem}

\begin{corollary}\label{classification}
For every real normed space $X$,
\[
      \Lip_0(X)\text{ is Grothendieck}\quad\Longleftrightarrow\quad
      \dim X\le1.
\]
In particular, $\Lip_0(\R^n)$ is not Grothendieck for any
$n\ge2$, regardless of the norm on $\R^n$.
\end{corollary}

\begin{proof}
The zero-dimensional case is immediate. Every one-dimensional
real normed space is linearly isometric to $\R$. Differentiation
identifies $\Lip_0(\R)$ isometrically with $L_\infty(\R)$, with
inverse $g\mapsto(x\mapsto\int_0^x g(t)\,dt)$. The latter space
is Grothendieck by \cite{G}. The remaining cases follow from
Theorem~\ref{main}.
\end{proof}

Candido, C\'uth and Doucha proved that $\Lip_0(\Z^n)$ and
$\Lip_0(\R^n)$ are isomorphic \cite[Corollary~2.5]{CCD} and
asked whether $\Lip_0(\Z^n)$ is Grothendieck for every $n$
\cite[Question~9]{CCD}. By Theorem~\ref{main} the answer is
negative for $n\ge2$. For $n=1$, first differences identify
$\Lip_0(\Z)$ isometrically with the Grothendieck space
$\ell_\infty(\Z)$.

The use of primitives of sign functions on different fibres is
motivated by Kania and K\k{a}kol's proof of the failure of
Kwapie\'n's property~(K) for certain Lipschitz-free spaces
\cite[(4)--(5)]{KK}. We take the coefficients of the horizontal
differences of $f$ against a sequence of orthogonal signs.
On each fixed row these coefficients tend to zero. To interpolate
arbitrary data in $c_0$ we evaluate each coefficient at a different
point of $\beta\Z$. Lemma~\ref{uniform} gives uniform convergence
on a set of points suitable for this purpose.

\section{The lattice operator}

\begin{lemma}\label{uniform}
Let $S$ be a homeomorphism of a nonempty compact Hausdorff space $K$
such that every two-sided orbit is dense. Suppose $u_j\in C(K)$,
$u_j(q)\to0$ for every $q\in K$, and
$\|u_j\circ S-u_j\|_\infty\to0$. Then $\|u_j\|_\infty\to0$.
\end{lemma}

\begin{proof}
Fix $\varepsilon>0$. The closed sets
\[
 F_m=\bigcap_{j\ge m}\{q\in K:|u_j(q)|\le\varepsilon\},
 \qquad m\ge1,
\]
cover $K$. By the Baire category theorem, some $F_m$ contains
a nonempty open set $V$. Since every orbit meets $V$, compactness
gives a finite set $A\subset\Z$ with $K=\bigcup_{h\in A}S^{-h}V$.
For $q\in K$ choose $h\in A$ with $S^hq\in V$. For $j\ge m$,
telescoping along the orbit gives
\[
 |u_j(q)|\le \varepsilon+
        \max_{h\in A}|h|\,\|u_j\circ S-u_j\|_\infty.
\]
Take the supremum over $q$, then let $j\to\infty$ and
$\varepsilon\downarrow0$.
\end{proof}

For $p=1,\infty$ write $X_p=\Lip_0(\Z^2,\|\cdot\|_p)$, with the
origin as base point. Since $\|\cdot\|_\infty\le\|\cdot\|_1$,
we have $B_{X_\infty}\subset B_{X_1}$. Fix a free ultrafilter
$\U$ on $\N$ for the rest of the paper.

\begin{proposition}\label{lattice}
There is a linear operator $T\colon X_1\to c_0$ such that
\[
              T(B_{X_\infty})=T(B_{X_1})=B_{c_0}.
\]
\end{proposition}

\begin{proof}
\emph{Horizontal differences.}
For $v\in\ell_\infty(\Z)$ put
\[
       \mean_x v(x)=\lim_{N\to\U}\frac1N\sum_{x=0}^{N-1}v(x).
\]
This is a positive linear functional of norm one. Shifting the
summation interval by one changes the averages by at most
$2\|v\|_\infty/N$. Thus $\mean$ is shift invariant, and on periodic
sequences it is the average over a period.

For $j\ge1$ put $L_j=2^j$ and $r_j(x)=(-1)^{\lfloor x/L_j\rfloor}$.
Then $\mean_x r_i(x)r_j(x)=\delta_{ij}$, since for $i<j$ each
constant block of $r_j$ consists of whole periods of $r_i$.
For $f\in X_1$ set
\[
 d_y(x)=f(x+1,y)-f(x,y),\qquad
 a_j(y)=\mean_x r_j(x)d_y(x).
\]
Expanding the mean of the square of $d_y-\sum_{j=1}^m a_j(y)r_j$
gives
\begin{equation}\label{bessel}
       \sum_{j=1}^m |a_j(y)|^2
       \le \mean_x d_y(x)^2\le\|f\|_{X_1}^2
       \qquad(y\in\Z,\ m\ge1).
\end{equation}
Set $v_y(x)=f(x,y+1)-f(x,y)$. Shift invariance gives
\begin{align*}
 a_j(y+1)-a_j(y)
   &=\mean_x r_j(x)\big(v_y(x+1)-v_y(x)\big)\\
   &=\mean_x\big(r_j(x-1)-r_j(x)\big)v_y(x).
\end{align*}
The absolute value of the sign difference is $2$ on $L_j\Z$
and zero elsewhere. Hence
\begin{equation}\label{shift}
       \sup_{y\in\Z}|a_j(y+1)-a_j(y)|
               \le 2L_j^{-1}\|f\|_{X_1}.
\end{equation}

\emph{Choice of rows.}
Let $S$ denote the homeomorphism of the Stone--\v{C}ech
compactification $\beta\Z$ induced by $y\mapsto y+1$.
Write $\widehat a$ for the continuous extension of
$a\in\ell_\infty(\Z)$ to $\beta\Z$.
Choose a minimal nonempty closed set $K\subset\beta\Z$ with
$S(K)=K$. Such a set exists by compactness and Zorn's lemma.
The closure of each two-sided orbit in $K$ equals $K$ by minimality.

For each $m$, \eqref{bessel} extends by continuity to $\beta\Z$.
Thus $(\widehat a_j(q))_{j\ge1}\in\ell_2$ for every $q\in K$.
By \eqref{shift} and Lemma~\ref{uniform},
\[
                   \sup_{q\in K}|\widehat a_j(q)|\longrightarrow0.
\]
Fix $p\in K$ independently of $f$. Define
\begin{equation}\label{operator}
           q_j=S^{2L_j}p,\qquad (Tf)_j=\widehat a_j(q_j).
\end{equation}
The preceding limit shows that $Tf\in c_0$. The operator is linear,
and \eqref{bessel} gives $\|Tf\|_\infty\le\|f\|_{X_1}$.

\emph{Finite interpolation.}
Let $b=(b_1,\ldots,b_m,0,\ldots)\in B_{c_0}$. Put $P=2^{m+3}$.
The closures in $\beta\Z$ of the residue classes modulo $P$
partition $\beta\Z$, as is seen by extending their indicator
functions. Choose $a\in\Z$ such that $p\in\overline{a+P\Z}$.
For $1\le j\le m$ set $E_j=a+2L_j+P\Z$. Then
$q_j\in\overline{E_j}$. For $i<j\le m$,
\begin{equation}\label{separate}
       \dist(E_i,E_j)=2(L_j-L_i)\ge L_j,
\end{equation}
since $2(L_j-L_i)<P/2$ and $L_i\le L_j/2$.

Define $H_j\colon\Z\to\R$ by
\[
       H_j(0)=-L_j/2,\qquad H_j(x+1)-H_j(x)=r_j(x).
\]
It is $2L_j$-periodic and $1$-Lipschitz, with $|H_j|\le L_j/2$.
On $D=\Z\times\bigcup_{j=1}^m E_j$ prescribe
\[
                  g(x,y)=b_jH_j(x)\qquad(y\in E_j).
\]
On rows from the same $E_j$ the difference of two values is
bounded by $|x-x'|$. If $y\in E_i$, $y'\in E_j$ and $i<j$, then
\[
 |g(x,y)-g(x',y')|\le (L_i+L_j)/2\le L_j\le |y-y'|
\]
by \eqref{separate}. Thus $g$ is $1$-Lipschitz for the maximum norm.

Use McShane's extension \cite{McS} and subtract the value at zero,
\[
 G(z)=\inf_{w\in D}\big(g(w)+\|z-w\|_\infty\big),
 \qquad f(z)=G(z)-G(0).
\]
Then $f\in B_{X_\infty}$. For $y\in E_j$ we have $d_y=b_jr_j$,
so $a_j=b_j$ on $E_j$. By \eqref{operator}, $(Tf)_j=b_j$ for
$j\le m$.

It remains to check the tail. Translation by $(2L_m,0)$ preserves
both $D$ and $g$. Changing variables in the infimum shows that
$G$ has the same period. For $j>m$, $2L_m$ divides $L_j$, so
\[
 \sum_{x=kL_j}^{(k+1)L_j-1} d_y(x)
       =f((k+1)L_j,y)-f(kL_j,y)=0
       \qquad(k,y\in\Z).
\]
Hence $r_jd_y$ is $2L_j$-periodic with mean zero. This proves
$(Tf)_j=0$ for all $j>m$.

\emph{Passage to the closed ball.}
For $0\ne b\in B_{c_0}$ list the distinct positive values of $|b_j|$
in decreasing order $t_1>t_2>\cdots$. If the list ends at $t_s$,
put $t_{s+1}=0$ and stop the sums below at $s$. Otherwise $t_k\to0$.
The vectors
\[
 b^{(k)}_j=\sgn(b_j)\mathbf 1_{\{|b_j|\ge t_k\}}
\]
are finitely supported. Telescoping in each coordinate gives
\[
 b=\sum_k(t_k-t_{k+1})b^{(k)},\qquad
 \sum_k(t_k-t_{k+1})=\|b\|_\infty.
\]
Choose $f_k\in B_{X_\infty}$ with $Tf_k=b^{(k)}$.
The series $\sum_k(t_k-t_{k+1})f_k$ converges in $X_\infty$ to
a preimage of $b$ of norm at most $\|b\|_\infty$. The zero vector
has the zero preimage.
\end{proof}

\section{Normed spaces and bounded Lipschitz functions}

\begin{proof}[Proof of Theorem~\ref{main}]
Let $M$ be a pointed metric space containing points $a_z$, $z\in\Z^2$, with
\begin{equation}\label{sandwich}
 \|z-w\|_\infty\le d(a_z,a_w)\le\|z-w\|_1
                 \qquad(z,w\in\Z^2).
\end{equation}
Then $Rf(z)=f(a_z)-f(a_0)$ defines a linear contraction
$R\colon\Lip_0(M)\to X_1$. For $g\in B_{X_\infty}$ the prescription
$a_z\mapsto g(z)$ is $1$-Lipschitz by the first inequality in
\eqref{sandwich}. Extend it to $M$ by McShane's theorem and
subtract its value at the base point of $M$. The resulting
$f\in B_{\Lip_0(M)}$ satisfies $Rf=g$. Thus
\[
           B_{X_\infty}\subset R(B_{\Lip_0(M)})\subset B_{X_1}.
\]
Proposition~\ref{lattice} gives the assertion for $Q=TR$.

In $\Z^n$ take the first two coordinate directions. In $X$ choose
a two-dimensional subspace and fix a determinant on it.
Take $u,v$ in its closed unit ball maximizing $|\det(u,v)|$.
The maximum is positive. For $w=xu+yv\ne0$, replacing $u$ by
$w/\|w\|$ gives $|x|\,|\det(u,v)|\le\|w\|\,|\det(u,v)|$.
Replacing $v$ instead gives $|y|\le\|w\|$. Hence
\[
       \max\{|x|,|y|\}\le\|xu+yv\|\le |x|+|y|.
\]
Thus $a_{(x,y)}=xu+yv$ satisfies \eqref{sandwich}.

Finally, put $E=\Lip_0(M)$. The equality $Q(B_E)=B_{c_0}$
gives the quotient isometry and makes $Q^*\colon\ell_1\to E^*$
an isometry. The sequence $(Q^*e_j)$ is weak$^*$ null since
$(Q^*e_j)(f)=(Qf)_j\to0$ for every $f\in E$. The functional
$Q^*a\mapsto\sum_j a_j$ on $Q^*(\ell_1)$ extends by Hahn--Banach
to an element of $E^{**}$ taking the value one on every $Q^*e_j$.
Thus $(Q^*e_j)$ is not weakly null.
\end{proof}

Let $\Lip_b(M)$ denote the space of bounded Lipschitz functions
with norm $\|f\|_{\Lip_b}=\max\{\|f\|_\infty,\|f\|_{\Lip}\}$.

\begin{corollary}\label{square}
If $M$ contains an isometric copy of the Euclidean unit square,
both $\Lip_0(M)$ and $\Lip_b(M)$ admit a linear operator mapping
the closed unit ball onto $B_{c_0}$. If the copy is only
bi-Lipschitz, both spaces still admit a bounded linear surjection
onto $c_0$.
\end{corollary}

\begin{proof}
Identify the square with its image in $M$. For $m\ge1$ put
\[
  c_m=(2^{-m},1/2),\qquad \rho_m=2^{-m}/(16m),\qquad
  D_m=\{c_m+\rho_m z:z\in\Z^2,\ \|z\|_\infty\le m\}.
\]
For either domain space, define a contraction into $X_1$ by
\[
       Uf(z)=\lim_{m\to\U}
           \frac{f(c_m+\rho_m z)-f(c_m)}{\rho_m}.
\]
For fixed $z$ take the terms with $m<\|z\|_\infty$ to be zero.
For fixed $z,w$ and all sufficiently large $m$, the two points
belong to $D_m$. Hence
$|Uf(z)-Uf(w)|\le\|f\|_{\Lip}\|z-w\|_2$ and $U$ is contractive.

Given $g\in B_{X_\infty}$, prescribe
$h(c_m+\rho_m z)=\rho_m g(z)$ on $D_m$. These values are
$1$-Lipschitz on each grid and bounded there by $2^{-m}/16$.
Each grid lies within $2^{-m}/8$ of its centre. For $i<j$ the
centres are at least $2^{-i}/2$ apart, so
$\dist(D_i,D_j)\ge (2^{-i}+2^{-j})/16$.
The prescription is therefore $1$-Lipschitz on the union.
Extend it to $M$ and truncate to $[-1,1]$ for $\Lip_b(M)$,
or subtract its value at the base point for $\Lip_0(M)$.
In either case we obtain a unit ball element $f$ with $Uf=g$.
Apply Proposition~\ref{lattice} to $TU$.

For a bi-Lipschitz copy, pullback to the square, with subtraction
of the base value in the pointed case, is a bounded linear
surjection by the same extension theorem. In the bounded case
truncate the extension at the supremum norm of the prescribed
function. Compose with the operator on the square.
\end{proof}

The conclusion for $\Lip_b(M)$ applies in particular to $\R^n$
with the Euclidean norm for $n\ge2$.

If $\Lip(X)$ denotes all Lipschitz functions on $X$ with the norm
$|f(0)|+\|f\|_{\Lip}$, the map $f\mapsto(f(0),f-f(0))$ identifies
$\Lip(X)$ isometrically with $\R\oplus_1\Lip_0(X)$. Thus
Corollary~\ref{classification} also holds for $\Lip(X)$, since
a finite-dimensional summand does not affect the Grothendieck
property. For $\dim X\ge2$, composing $Q$ with $f\mapsto f-f(0)$
again maps the closed unit ball onto $B_{c_0}$.

\section*{Acknowledgments}

GPT-Astra 6.3 generated the entire manuscript, including the mathematical
arguments, proofs and \LaTeX{} source. The author obtained the manuscript
only after an initial request to solve the problem and a series of
follow-up prompts. The author's role was limited to providing these
prompts. The author contributed no original mathematical work or text.

\end{document}